\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.95in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Common low eigenvalues and heat invariants on collapsing circle quotients},
pdfsubject={Laplace spectra, curvature pinching and homotopy type},
pdfkeywords={Laplace spectrum, circle quotients, sectional curvature, collapse, heat invariants}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\scal}{scal}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\tr}{Tr}
\DeclareMathOperator{\SU}{SU}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\dd}{\mathrm d}
\newcommand{\dV}{\,\mathrm dV}
\newcommand{\TT}{\mathbb T}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\makeatletter
\def\ps@paper{\def\@oddfoot{}\def\@evenfoot{}%
\def\@oddhead{\normalfont\scriptsize\hfil
 LOW EIGENVALUES AND HEAT INVARIANTS ON CIRCLE QUOTIENTS\hfil
 \llap{\normalfont\small\thepage}}%
\def\@evenhead{\normalfont\scriptsize\rlap{\normalfont\small\thepage}\hfil
 LOW EIGENVALUES AND HEAT INVARIANTS ON CIRCLE QUOTIENTS\hfil}}
\makeatother
\title{Common low eigenvalues and heat invariants\\ on collapsing circle quotients}
\date{}
\begin{document}
\begin{abstract}
We study the low Laplace spectrum of circle quotients whose volume tends to zero. For each fixed \(k\ge1\) and every sufficiently large integer \(R\), we construct at least \(cR^2/\log R\) pairwise nonhomeomorphic closed simply connected \(n\)-manifolds of volume \(v/R\). They share at least \(cR^{n-1}\) initial eigenvalues, counted with multiplicity, and the heat coefficients \(a_0,\ldots,a_k\). Their coefficients \(a_{k+1}\) are pairwise distinct. In dimension seven the sectional curvatures are uniformly pinched between positive constants. In dimensions \(4m+1\ge9\) the examples have a common homotopy type, nonnegative sectional curvature and a uniform positive Ricci lower bound. In dimension nine we also obtain positive sectional pinching under an invariant metric hypothesis of Liu and Xu. For a homogeneous family we determine the first difference in spectral multiplicities, even at fixed scalar curvature.
\end{abstract}
\maketitle

\section{Introduction}

Can the volume and finitely many Laplace eigenvalues determine the topology under two-sided sectional curvature bounds? We count eigenvalues of the nonnegative Laplacian on functions with multiplicity, starting at zero. Our examples also match all integrals of products of corresponding low eigenfunctions and, in Theorem~\ref{secondheat}, any finite initial list of heat coefficients.

Kapovitch, Petrunin and Tuschmann \cite[Question~1.1]{KPT} asked whether bounds on sectional curvature and diameter imply finiteness of the diffeomorphism types within a fixed homotopy type. In every dimension \(n\ge10\) they constructed infinitely many pairwise nonhomeomorphic simply connected examples of one homotopy type with \(0\le\sec\le1\), positive Ricci curvature and uniformly bounded diameter \cite[Theorem~A]{KPT}. Liu and Xu \cite{LX1,LX2} considered positive sectional curvature in dimension nine. In \cite[Section~2]{LX2} they vary the quotient circle in a fixed torus action on \(S^5\times S^5\).

We vary two integer weights and fix the transverse metric. At each scale \(R\) we shorten the residual circle so that the volume and the Laplacian on invariant functions are independent of the weights. Every nontrivial character has energy at least a constant times \(R^2\), so only invariant functions contribute below a common cutoff.

\begin{theorem}\label{main}
In each of the following cases there are constants \(c,v,\Lambda,\delta>0\) such that for every sufficiently large integer \(R\) there are at least \(cR^2/\log R\) pairwise nonhomeomorphic closed simply connected homogeneous \(n\)-manifolds of volume \(v/R\).
\begin{enumerate}
\item[\rm (i)] For \(n=7\) one has \(\delta\le\sec\le1\).
\item[\rm (ii)] For \(n=4m+1\), \(m\ge2\), one has \(0\le\sec\le1\) and \(\Ric\ge\delta g\). All manifolds have the homotopy type of \((S^{2m+1}\times S^{2m+1})/S^1\) with scalar weights \((2,-1)\).
\end{enumerate}
In either case the spectra in \([0,\Lambda R^2)\) agree and contain at least \(cR^{n-1}\) eigenvalues. The total scalar curvatures are pairwise distinct. Orthonormal eigenbases below the cutoff can be chosen so that the integral of every finite product of corresponding eigenfunctions is the same throughout the family.
\end{theorem}

\begin{theorem}\label{positive}
Suppose the circle quotient of \(S^5\times S^5\) with scalar weights \((2,-1)\) admits a positively curved metric invariant under the simultaneous diagonal action with weights \((2,5,-7)\) on each factor. Then the conclusions of Theorem~\ref{main}\textup{(ii)} in dimension nine hold with \(\delta\le\sec\le1\), without the homogeneity assertion.
\end{theorem}

The hypothesis of Theorem~\ref{positive} is the precise metric existence statement in \cite[Theorem~1.2]{LX2}. We give the implication separately. Neither construction in Theorem~\ref{main} uses that hypothesis. The homotopy identification uses the preprint of Shen and Su \cite[Lemma~9.2]{SS}. Section~\ref{topsec} also gives a finiteness argument independent of that classification.

\begin{theorem}\label{same}
Let \(n=4m+1\), \(m\ge2\). Along an unbounded sequence of real scales \(R\) there are families of
\[
  \exp\!\left((2\log 2+o(1))\,\frac{\log R}{\log\log R}\right)
\]
closed simply connected homogeneous manifolds with the homotopy type and curvature bounds in Theorem~\ref{main}\textup{(ii)}. They have volume \(v/R\) and the same low spectral agreement, including the product integrals. The scalar curvature is constant and independent of \(R\). Within each family the coefficients of \(p_1\) relative to the square of a generator of \(H^2\) agree, and the full spectra are pairwise distinct. For \(m\ge4\) the manifolds are pairwise nonhomeomorphic. For \(m=2,3\) the metrics in each family can be realized on a single smooth manifold.
\end{theorem}

The leading constant \(2\log 2\) is optimal for the metrics \eqref{cpmetric} in the range \eqref{pairs} with fixed scalar curvature. Shen and Su \cite[Corollary~10.2]{SS} used representations by two squares to obtain many homogeneous Einstein metrics on a single manifold. Here we impose a sector and congruence conditions on the representations. The resulting metrics have identical low spectra. Their first discrepancy is determined in Proposition~\ref{firstdiff}.

We use the heat coefficients with the normalization
\[
   \tr(e^{-t\Delta_g})\sim (4\pi t)^{-n/2}
                  \sum_{j\ge0} a_j(g)t^j .
\]

\begin{theorem}\label{secondheat}
Fix an integer \(k\ge1\). For every sufficiently large integer \(R\) there are at least \(cR^2/\log R\) pairwise nonhomeomorphic closed simply connected \(n\)-manifolds of volume \(v/R\) with the low spectral agreement of Theorem~\ref{main}, including the product integrals, such that
\[
     a_0,\ldots,a_k\ \text{agree},\qquad
     a_{k+1}\ \text{takes pairwise distinct values}.
\]
The following bounds hold with constants independent of \(R\).
\begin{enumerate}
\item[\rm (i)] For \(n=7\) one has \(\delta\le\sec\le1\).
\item[\rm (ii)] For \(n=4m+1\), \(m\ge2\), one has \(0\le\sec\le1\), \(\Ric\ge\delta g\) and the homotopy type of Theorem~\ref{main}\textup{(ii)}.
\item[\rm (iii)] In dimension nine, under the hypothesis of Theorem~\ref{positive}, one has the same homotopy type and \(\delta\le\sec\le1\).
\end{enumerate}
\end{theorem}

The constants may depend on \(n\) and \(k\). The metrics need not be homogeneous. We vary the circle connection by forms with disjoint supports. A calculation on the three-dimensional Heisenberg group gives the highest degree terms of the local heat invariants. These terms allow us to vary the integrated coefficients independently while keeping the low eigenfunctions fixed. Corollary~\ref{together} combines this variation with the arithmetic construction of Theorem~\ref{same}.

For the classical decomposition of the Laplacian under Riemannian submersions with totally geodesic fibers see B\'erard-Bergery and Bourguignon \cite{BB}. Here the residual orbit length can vary over the base. The spectral prescription theorem of Colin de Verdi\`ere \cite{CdV} allows one to prescribe finite spectral data by varying the metric. Sutton \cite{Sutton} constructed isospectral simply connected homogeneous spaces. In a different curvature regime, Lebedev \cite{Leb} obtained arbitrarily long identical initial spectra on hyperbolic surfaces of fixed genus. Schaefer \cite{Sch} proved that the full spectrum together with all indexed triple products determines the isometry class. Here even products of arbitrary length involving only the low eigenfunctions fail to determine the homeomorphism type. The common volume is fixed within each family and tends to zero as \(R\) grows. A uniform positive lower volume bound would force finiteness by Bonnet--Myers and Cheeger's theorem \cite{Ch}.

\section{The quotient metrics and the common spectrum}

Let a two-torus act smoothly and locally freely on a closed simply connected manifold \(P^{n+1}\). Write \(\xi,\eta\) for the generators of the two circle factors, with parameter of period \(2\pi\). We allow a finite ineffective kernel. Assume the first circle acts freely and write \(\pi:P\to M\) for its quotient. Let \(g\) be a metric on \(M\) invariant under the second circle. The length \(\rho\) of its generating field is everywhere positive. On \(P\) write
\begin{equation}\label{base}
 \pi^*g=g_B+\rho^2\theta^2,\qquad
 \theta=\frac{\pi^*g(\eta,\cdot)}{\pi^*g(\eta,\eta)} .
\end{equation}
Here \(g_B\) is the pullback of the transverse metric on \(B=P/\TT^2\). Choose an invariant one-form \(\omega\) with \(\omega(\xi)=1\) and \(\omega(\eta)=0\). For instance take the coframe dual to the two generators on each orbit and extend it by zero on the orthogonal complement for an invariant metric. Both \(\dd\omega\) and \(\dd\theta\) are horizontal by Cartan's formula.

For coprime integers \(r>0,s\), assume the circle generated by \(r\xi+s\eta\) acts freely. Denote the projection onto its quotient by \(\pi_{r,s}:P\to M_{r,s}\). For \(R>0\) use the metric
\begin{equation}\label{metric}
 \boxed{\displaystyle
   \pi_{r,s}^*g_{r,s;R}
        =g_B+\frac{\rho^2}{R^2}(r\theta-s\omega)^2 .}
\end{equation}
This invariant tensor has kernel precisely \(\R(r\xi+s\eta)\) and is positive on the quotient. The fields and tensors in \eqref{base}--\eqref{metric} are defined on the smooth total space. Computations on \(B\) can equivalently be made on local transverse slices. In particular, no freeness assumption on the whole torus is needed.

\begin{proposition}\label{window}
The volume of \(g_{r,s;R}\) is \(\vol(M,g)/R\). Below \(R^2/\max_M\rho^2\) the spectrum is exactly that of the Laplacian of \(g\) restricted to second-circle invariant functions, truncated at the same bound. In this range one may match all integrals of products as in Theorem~\ref{main}. The range contains at least \(c_0 R^{n-1}\) eigenvalues for all sufficiently large \(R\), with \(c_0>0\) independent of \(r,s\).
\end{proposition}

\begin{proof}
On \(P\) add \(\omega^2\) to each of \eqref{base} and \eqref{metric}. The new orbit generator \(r\xi+s\eta\) has length \(r\) for the second metric. The old generator \(\xi\) has length one for the first. In the vertical coframe \((\omega,\theta)\) the ratio of volume densities is \(r/R\), since
\[
 \omega\wedge \frac{\rho}{R}(r\theta-s\omega)
       =\frac rR\,\omega\wedge\rho\theta .
\]
Thus integration along the free circle fibers gives, for every torus-invariant function \(f\) written also on the quotients,
\begin{equation}\label{integrate}
 \int_{M_{r,s}} f\dV_{g_{r,s;R}}
  =\frac{1}{2\pi r}\frac rR
     \int_P f\dV_{\pi^*g+\omega^2}
  =\frac1R\int_M f\dV_g .
\end{equation}
This yields the volume formula. The squared norm of \(\dd f\) is the same for both quotient metrics because \(\dd f\) kills both generators. Thus the \(L^2\) and Dirichlet forms on invariant functions both acquire the factor \(1/R\). The restricted Laplacians are unitarily equivalent. Multiplying a real orthonormal invariant eigenbasis on \(M\) by \(\sqrt R\) gives the required bases on the quotients. For a product of \(\ell\) elements, \eqref{integrate} multiplies its integral on \(M\) by \(R^{\ell/2-1}\).

The Laplacian commutes with the residual circle. Each complex eigenspace splits into torus characters on \(P\). A character \((a,b)\in\Z^2\) descending to \(M_{r,s}\) satisfies \(ar+bs=0\). Since \(\gcd(r,s)=1\), we have \(r\mid b\), and \(b=0\) forces \(a=0\). Thus every nontrivial character has \(|b|\ge r\). On its functions, \(\eta f=\sqrt{-1}\,b f\) and \(|\eta|_{g_{r,s;R}}=r\rho/R\). Consequently
\[
 |\nabla f|^2\ge \frac{|\eta f|^2}{|\eta|^2}
      =\frac{b^2R^2}{r^2\rho^2}|f|^2
      \ge\frac{R^2}{\max_M\rho^2}|f|^2 .
\]
Integration gives the same lower bound for the Rayleigh quotient. This excludes all nontrivial characters from the open spectral window.

Finally choose a relatively compact coordinate cube in the regular part of \(B\). On a smaller cube the metric and the pushed-forward volume density are uniformly comparable with the Euclidean ones. The first Dirichlet Rayleigh quotient on a subcube of side \(h\) is at most \(C h^{-2}\), by the product of the first sine functions. Choose \(A\) so that \(C/A^2<1/\max_M\rho^2\). For large \(R\) we can fit at least \(c_0R^{n-1}\) disjoint subcubes of side \(A/R\) in the smaller cube. Extend the test functions by zero and lift them to the quotient. They belong to \(H^1\), and their supports overlap at most on the boundaries of the subcubes. Hence every nonzero linear combination has Rayleigh quotient strictly below the cutoff. The min--max principle gives the claim.
\end{proof}

\section{Curvature and the full spectrum}

\begin{lemma}\label{open}
If \(g\) has positive sectional curvature, the metrics \eqref{metric} have common positive lower and finite upper sectional curvature bounds whenever \(r/R\) is sufficiently close to \(1\) and \(s/R\) is sufficiently close to \(0\).
\end{lemma}

\begin{proof}
On \(P\) the metric \(\pi_{r,s}^*g_{r,s;R}+\omega^2\) tends smoothly to \(\pi^*g+\omega^2\) as \((r/R,s/R)\to(1,0)\). The horizontal space of the submersion \(\pi_{r,s}\) is always \(\ker\omega\). The vertical unit vector is \(\xi+(s/r)\eta\). For horizontal orthonormal vectors \(X,Y\), O'Neill's formula \cite{ON} gives
\[
 K_{g_{r,s;R}}(\dd\pi_{r,s}X,\dd\pi_{r,s}Y)
  = K_{\pi_{r,s}^*g_{r,s;R}+\omega^2}(X,Y)
    +\tfrac34\,\dd\omega(X,Y)^2 .
\]
Indeed, the vertical component of the horizontal bracket has norm \(|\dd\omega(X,Y)|\). Compactness of the bundle of horizontal two-planes gives both bounds.
\end{proof}

\begin{proposition}\label{heat}
The mean scalar curvature of \eqref{metric} is a constant independent of \(r,s,R\) minus
\begin{equation}\label{quad}
 \frac{1}{2R^2\vol(M,g)}
   \int_M \rho^2\,|r\,\dd\theta-s\,\dd\omega|_{g_B}^2\dV_g .
\end{equation}
The integral is a positive definite quadratic form in \((r,s)\). Distinct values at the same \(R\) imply distinct full spectra.
\end{proposition}

\begin{proof}
All transverse formulas can be checked on the regular part and extended on \(P\) by smoothness. Use basic horizontal fields \(X,Y\) and the vertical unit field \(Z=R\eta/(r\rho)\) on \(M_{r,s}\). The brackets satisfy
\[
 \langle[X,Y],Z\rangle=-\frac{\rho}{R}
     (r\,\dd\theta-s\,\dd\omega)(X,Y),\qquad
 [X,Z]=-X(\log\rho)Z .
\]
By the Koszul formula,
\begin{align*}
 \nabla_XY&=(\nabla^B_XY)^{\rm hor}
          -\frac{\rho}{2R}(r\,\dd\theta-s\,\dd\omega)(X,Y)Z,\\
 \langle\nabla_X Z,Y\rangle
     &=\frac{\rho}{2R}(r\,\dd\theta-s\,\dd\omega)(X,Y),\\
 \nabla_ZX&=\nabla_XZ+X(\log\rho)Z,\qquad
 \nabla_ZZ=-\nabla^B\log\rho .
\end{align*}
For horizontal orthonormal \(X,Y\), the horizontal curvature equation and the mixed curvature calculation give
\begin{align}
 K(X,Y)&=K_B(X,Y)-\frac{3\rho^2}{4R^2}
               (r\,\dd\theta-s\,\dd\omega)(X,Y)^2, \label{horiz}\\
 K(X,Z)&=-\Hess_B\log\rho(X,X)-\big(X(\log\rho)\big)^2+|\nabla_X Z|^2
 \notag\\
 &=-\frac{\Hess_B\rho(X,X)}{\rho}
    +\frac{\rho^2}{4R^2}|\iota_X(r\,\dd\theta-s\,\dd\omega)|^2 .
 \label{vert}
\end{align}
For the mixed term we used \(\langle\nabla_Z\nabla_XZ,X\rangle=-|\nabla_XZ|^2\), since \(\langle\nabla_XZ,X\rangle=0\). Summing over unordered pairs and doubling, with \(|\Omega|^2=\sum_{i<j}\Omega(e_i,e_j)^2\), yields
\begin{equation}\label{scalar}
 \scal_{g_{r,s;R}}
 =\scal_B-\frac{2\Delta_B\rho}{\rho}
        -\frac{\rho^2}{2R^2}|r\,\dd\theta-s\,\dd\omega|^2 .
\end{equation}
Here \(\Delta_B=\operatorname{div}_B\nabla^B\) has the opposite sign to the nonnegative spectral Laplacian. Integrating by \eqref{integrate} and dividing by the volume gives \eqref{quad}.

If a real linear combination of \(\dd\theta,\dd\omega\) vanishes, the same combination of \(\theta,\omega\) is exact since \(P\) is simply connected. Integrating around the two generating circles forces both coefficients to vanish. This proves positive definiteness. Finally, for the nonnegative function Laplacian the heat trace begins with
\[
 (4\pi t)^{-n/2}\left(\vol+\frac t6\int\scal\dV+O(t^2)\right)
 \quad(t\downarrow0)
\]
by \cite[Eq.~(4.27)]{Vas}. The volumes agree by \eqref{integrate}.
\end{proof}

\section{Counting different quotients}

The topological invariant and the integral in \eqref{quad} need not be proportional. We select weights separating both simultaneously.

\begin{lemma}\label{count}
Fix an integer \(D\ge1\), \(0<\epsilon<1\) and finitely many positive definite real binary quadratic forms. For every sufficiently large \(R\), there are at least \(c_1R^2/\log R\) pairs
\begin{equation}\label{pairs}
 R<r\le(1+\epsilon)R,\quad 0<s\le\epsilon R,\quad
 r\equiv1,\quad s\equiv0\pmod D,\quad \gcd(r,s)=1
\end{equation}
on which each of the forms separately takes pairwise distinct values.
\end{lemma}

\begin{proof}
Before coprimality there are \(\epsilon^2 R^2/D^2+O(R)\) pairs. A common prime divisor \(p\) cannot divide \(D\). The number of pairs it removes is at most
\[
 \left(\frac{\epsilon R}{Dp}+1\right)\frac{\epsilon R}{Dp}.
\]
Since \(\sum_{j\ge2}j^{-2}<1\) and \(\sum_{j\le R}j^{-1}=O(\log R)\), at least \(c_2R^2\) pairs remain.

For one form consider distinct lattice points \(x,y\) from \eqref{pairs} with the same value. The nonzero vectors \(x-y\) and \(x+y\) are orthogonal for its polar inner product. Each unoriented line determines a unique orthogonal line and this correspondence is an involution. If \(u,v\) are primitive lattice directions of such a pair of lines, the number of possibilities for the two vectors is at most
\[
 \frac{C R^2}{|u|\,|v|}
 \le \frac{C R^2}{2}\left(\frac1{|u|^2}+\frac1{|v|^2}\right).
\]
The lattice norms are Euclidean. Both lengths are at most \(6R\), and each direction occurs at most once in either position in the sum over ordered pairs of lines. The two vectors determine \(x,y\) uniquely. Since the annulus \(j\le |u|<j+1\) contains \(O(j)\) lattice points for \(j\ge1\), the number of ordered coincidences is at most
\[
 C R^2\sum_{\substack{u\in\Z^2\\0<|u|\le6R}} |u|^{-2}
       =O(R^2\log R)
\]
ordered coincidences. This argument works for irrational coefficients as well, since an orthogonal line with no lattice direction contributes nothing.

Join two pairs by an edge when they agree for at least one form. In a uniformly random ordering keep every vertex preceding all its neighbors. The retained set is independent and its expected size is
\[
 \sum_x\frac{1}{1+\deg(x)}
 \ \ge\ \frac{(\#\text{ vertices})^2}
             {\#\text{ vertices}+2\,\#\text{ edges}}
 \ \ge\ c_1 R^2/\log R .\qedhere
\]
\end{proof}

For Theorems~\ref{main} and~\ref{positive} we use this lemma for the integral in \eqref{quad} and one topological quadratic form. Theorem~\ref{secondheat} needs only the topological form. The homotopy exact sequence of the free circle action gives simple connectivity of every quotient. Whenever an upper curvature bound has been obtained, a single constant rescaling of all metrics makes it at most one. Multiplying the metrics by a common constant \(C\) multiplies the volumes by \(C^{n/2}\) and the eigenvalues by \(C^{-1}\). Thus \(\Lambda=1/(C\max_M\rho^2)\) works by Proposition~\ref{window}. The normalization of eigenfunctions changes all product integrals of a given degree by the same factor.

\section{Homogeneous examples}

\subsection{Positive pinching in dimension seven}
On \(P=\SU(3)\), take the two right circle actions with diagonal weights
\[
                    (1,1,-2),\qquad (1,0,-1).
\]
They generate the maximal torus. The reference quotient is the Aloff--Wallach space \(W_{1,1}\). Use the positively curved homogeneous metric of Aloff and Wallach \cite{AW,Zil}, obtained by shrinking the \(\mathrm U(2)\) directions of a bi-invariant metric before quotienting by the first circle. Right multiplication by the diagonal torus preserves the metric upstairs, and hence the second circle acts by isometries downstairs. Choose \(\omega\) using the bi-invariant orthogonal complement of the torus. All tensors in \eqref{metric} are left invariant, so the quotient metrics are homogeneous.

The new circle has weights \((r+s,r,-2r-s)\) and acts freely for \(\gcd(r,s)=1\). In this case
\begin{equation}\label{aworder}
 \big|H^4(M_{r,s};\Z)\big|=3r^2+3rs+s^2 .
\end{equation}
Indeed, in the fibration \(\SU(3)\to M_{r,s}\to BS^1\) up to homotopy, the generator of \(H^3(\SU(3);\Z)\) transgresses to the restriction of the universal second Chern class, up to sign. This follows by naturality from the universal \(\SU(3)\)-bundle. If \(u\) generates \(H^2(BS^1;\Z)\), the restriction is
\[
 \big((r+s)r-(r+s)(2r+s)-r(2r+s)\big)u^2
             =-(3r^2+3rs+s^2)u^2 .
\]
The groups of the fiber in degrees \(1,2,4\) vanish, giving \eqref{aworder}. Take \(\epsilon\) small enough in Lemma~\ref{open}. Lemma~\ref{count} with \(D=1\), \eqref{aworder} and \eqref{quad}, together with Propositions~\ref{window} and \ref{heat}, proves Theorem~\ref{main}\textup{(i)}.

\subsection{Nonnegative curvature on Wang--Ziller bundles}
We use circle bundles studied by Wang and Ziller \cite{WZ}. On \(P=S^{2m+1}\times S^{2m+1}\), \(m\ge2\), take scalar circle actions with weights
\[
                 (2,-1),\qquad (1,0).
\]
The quotient in \eqref{metric} has scalar weights \((2r+s,-r)\) and the action is free for coprime \(r,s\). Write \(\alpha_1,\alpha_2\) for the unit Hopf connection forms. On \(B=\CP^m\times\CP^m\) use the product of the Fubini--Study metrics of holomorphic sectional curvature four, with K\"ahler forms \(\Omega_1,\Omega_2\). Thus \(\dd\alpha_i=2\Omega_i\). Choose
\[
 \rho=\tfrac14,\qquad \theta=\alpha_1+2\alpha_2,\qquad
 \omega=-\alpha_2 .
\]
These choices satisfy \eqref{base} for the quotient metric with horizontal part \(g_B\) and vertical part \(\theta^2/16\). Formula \eqref{metric} becomes
\begin{equation}\label{cpmetric}
 \pi_{r,s}^*g_{r,s;R}
 = g_B+\frac{(r\alpha_1+(2r+s)\alpha_2)^2}{16R^2}.
\end{equation}
The product of the two unitary groups acts transitively by isometries.

For orthonormal horizontal vectors \(X,Y\), subscripts on vectors denote the projections to the two factors. Equations \eqref{horiz}--\eqref{vert} give
\begin{align*}
 K(X,Y)
 &=\sum_{j=1}^2\left(|X_j\wedge Y_j|^2+3\Omega_j(X,Y)^2\right)\\
 &\quad-\frac{3}{16R^2}
       \big(r\Omega_1(X,Y)+(2r+s)\Omega_2(X,Y)\big)^2\\
 &\ge \sum_{j=1}^2 |X_j\wedge Y_j|^2+
  3\left(1-\frac{r^2+(2r+s)^2}{16R^2}\right)
          \sum_{j=1}^2\Omega_j(X,Y)^2,\\
 K(X,Z)&=\frac{r^2|X_1|^2+(2r+s)^2|X_2|^2}{16R^2}
          \ge\tfrac1{16}.
\end{align*}
For \(\epsilon\le1/10\) in \eqref{pairs}, \(r^2+(2r+s)^2\le (1.1^2+2.3^2)R^2<16R^2\). Thus \(0\le K(X,Y)\le K_B(X,Y)\le4\) and \(K(X,Z)\le 2.3^2/16\). The curvature with three horizontal entries and one vertical entry vanishes by the connection formulas preceding \eqref{horiz}, since \(\rho\) is constant and both K\"ahler forms are parallel. Every two-plane contains a horizontal unit vector, so its curvature is a convex combination of the two types above. The mixed Ricci terms also vanish. We obtain \(0\le\sec\le4\) and \(\Ric\ge g_{r,s;R}/16\). The assertion on homotopy types and the choice of distinct manifolds are proved in the next section.

\subsection{The first spectral disagreement}
\begin{proposition}\label{firstdiff}
Let \(m\ge2\) and let \((r,s)\) satisfy \eqref{pairs}. For the metric \eqref{cpmetric} before constant rescaling, the first eigenvalue on the orthogonal complement of the torus-invariant functions and its multiplicity on that complement are
\begin{equation}\label{firstlevel}
  16R^2+2m(3r+s),\qquad
  2\binom{r+m}{m}\binom{2r+s+m}{m}.
\end{equation}
For two distinct pairs in \eqref{pairs} at the same scale, the full spectral multiplicities first differ at the minimum of the two eigenvalues in \eqref{firstlevel}. This holds also when the two eigenvalues coincide.
\end{proposition}

\begin{proof}
In the original Hopf circles, the characters trivial on the quotient circle have weights \((\ell r,\ell(2r+s))\), \(\ell\in\Z\). The vertical unit vector is \(4R\eta/r\), so its contribution to the energy on such a character is \(16R^2\ell^2\) times the squared norm. The horizontal space upstairs is \(\ker\alpha_1\cap\ker\alpha_2\), with the round product metric. The quotient of the round product measure and the volume measure of \eqref{cpmetric} are proportional by transitivity. Hence horizontal Rayleigh quotients can be computed on the round product.

On the unit \(S^{2m+1}\) the degree \(d\) spherical harmonics have eigenvalue \(d(d+2m)\). A homogeneous polynomial of degree \(d\) has Hopf weights \(q\) with \(|q|\le d\), by counting holomorphic and antiholomorphic factors. Subtracting the unit Hopf derivative leaves horizontal eigenvalue
\[
          d(d+2m)-q^2\ \ge\ 2m|q|.
\]
Equality holds exactly at \(d=|q|\). The corresponding polynomials are holomorphic or antiholomorphic, hence harmonic, with dimension \(\binom{|q|+m}{m}\). The spherical harmonic expansion on the two factors therefore gives the minimum
\[
             16R^2\ell^2+2m|\ell|(3r+s)
\]
on each character. Among nontrivial characters, precisely \(\ell=\pm1\) attain the least value, proving \eqref{firstlevel}.

At every energy the invariant multiplicities agree. If the first noninvariant levels differ, only one quotient has an extra contribution at the smaller level. Otherwise the two sums \(S=3r+s\) agree. The excess multiplicity is
\[
  \frac{2}{(m!)^2}\prod_{j=1}^m (r+j)(S-r+j).
\]
For \(r_1<r_2<S/2\), subtracting the factor for \(r_1\) from that for \(r_2\) gives \((r_2-r_1)(S-r_1-r_2)>0\). All factors are positive. Thus the excess multiplicities differ, even when the common level also occurs in the invariant spectrum.
\end{proof}

\section{Homotopy type and positive pinching in dimension nine}\label{topsec}

\subsection{Diagonal weights}
For a free diagonal linear circle action on \(S^{2m+1}\times S^{2m+1}\) with weight lists \((a_i)_{i=1}^{m+1},(b_i)_{i=1}^{m+1}\), let \(u\) be the first Chern class of its principal circle bundle, up to sign. The classifying map has \(2m\)-connected homotopy fiber, so for \(m\ge2\) the integral cohomology in degrees two and four is generated freely by \(u,u^2\), respectively. The vertical tangent line and the two radial lines are trivial. Splitting the ambient complex representation into its weight lines therefore gives
\begin{equation}\label{pontryagin}
       p_1(TM_{r,s})=\sum_{i=1}^{m+1}(a_i^2+b_i^2)\,u^2 .
\end{equation}
A homeomorphism preserves the square of a generator. Novikov's theorem \cite{Nov} thus distinguishes quotients with different coefficients in \eqref{pontryagin}.

For \eqref{cpmetric} the coefficient is
\begin{equation}\label{cptop}
                  (m+1)\big((2r+s)^2+r^2\big).
\end{equation}
We show that a single congruence condition in \eqref{pairs} suffices for the prescribed homotopy type. We use the sufficiency direction of Shen and Su \cite[Lemma~9.2]{SS}. For these free diagonal quotients it suffices that the underlying real sums of the weight line bundles over \(\CP^m\) have equal reduced stable \(J\)-classes.

The reduced \(J\)-group of \(\CP^m\) is finite \cite{Adams}. Indeed the positive stable stems are finite and \(\CP^m\) has only finitely many cells. Choose \(D\) divisible by \(m!\) times its exponent. For the tautological line \(L\), the identity \(([L]-1)^{m+1}=0\) gives
\[
 [L]^D-1=\sum_{j=1}^m\binom Dj([L]-1)^j
      \quad\text{in } K^0(\CP^m).
\]
Write \(e\) for the exponent. For \(1\le j\le m\), the integer \(D/j!\) is divisible by \(e\), so \(\binom Dj=(D/j!)(D-1)\cdots(D-j+1)\) is divisible by \(e\). As \([L]\) is a unit, it follows that \([L]^a-[L]^b\) lies in \(e\widetilde K^0(\CP^m)\) whenever \(a\equiv b\pmod D\), including negative exponents. Realification followed by \(J\) kills each such difference. Since \(2r+s\equiv2\) and \(-r\equiv-1\pmod D\), the quotient has the homotopy type for weights \((2,-1)\). Applying Lemma~\ref{count} to \eqref{cptop} and the integral in \eqref{quad} proves Theorem~\ref{main}\textup{(ii)}.

\subsection{The action of Liu and Xu}
We now prove Theorem~\ref{positive}. Retain \(P=S^5\times S^5\) and the scalar first circle \((2,-1)\). Use the second circle of \cite[Eq.~(1.2)]{LX2} with the same weights \(d=(2,5,-7)\) on both factors. The resulting quotient has weights
\[
             a_i=2r+s d_i,\qquad b_j=-r+s d_j .
\]
At every point some coordinate in each factor is nonzero. The nine possible determinants of the two corresponding weight rows are
\[
       (d_i+2d_j)_{i,j}=
       \begin{pmatrix}6&12&-12\\9&15&-9\\-3&3&-21\end{pmatrix}.
\]
Thus the torus is locally free. Take \(D=840\) in \eqref{pairs}. If a prime \(p\) divides \(a_i\) and \(b_j\), it divides \(a_i+2b_j=s(d_i+2d_j)\). Each nonzero entry of the matrix divides \(840^2\). Hence either \(p\mid s\) or \(p\mid840\), and in both cases \(p\mid s\). Now \(p\mid b_j\) gives \(p\mid r\), contrary to coprimality. The quotient circle therefore acts freely.

Since \(\sum d_i=0\) and \(\sum d_i^2=78\), \eqref{pontryagin} gives
\[
          p_1(TM_{r,s})=(15r^2+156s^2)\,u^2 .
\]
The coefficient is \(15\) modulo \(24\), exactly as for the scalar weights \((2,-1)\). Shen and Su \cite[Theorem~1.8(i)]{SS} give the claimed homotopy type. With the invariant metric in the hypothesis, Lemma~\ref{open} gives uniform positive pinching for small \(\epsilon\). Lemma~\ref{count} separates both quadratic forms, and Propositions~\ref{window} and \ref{heat} finish the proof.

\subsection{Finiteness without a homotopy classification}
For completeness, the following argument extends \cite[Lemma~2.3]{LX2} to every \(m\ge2\). It permits the selection of a common homotopy type along an unbounded sequence of scales without using the identification in \cite{SS}.

For any free diagonal quotient the only nonzero homotopy groups through degree \(2m+1\) are \(\pi_2=\Z\) and \(\pi_{2m+1}=\Z^2\), by the circle fibration. The first Postnikov invariant over \(\CP^\infty\) is the pair of transgressions of the sphere classes. By naturality for the two coordinate projections, these are the Euler classes
\[
          \left(\prod_i a_i,\ \prod_j b_j\right)u^{m+1}.
\]
The two products are coprime since each cross-pair is coprime. Since \(\mathrm{GL}_2(\Z)\) acts transitively on primitive vectors, there is only one possible stage up to homotopy. For \(2m+1<j\le4m+1\) the groups \(\pi_j(S^{2m+1}\times S^{2m+1})\) are finite by Serre's theorem \cite{Serre}. Each preceding stage has finite type, so its cohomology with these finite coefficients is finite in each degree. Induction gives finitely many \((4m+1)\)-stages.

An equivalence of these stages gives a map of the manifolds inducing isomorphisms through degree \(4m+1\) on homotopy groups. Indeed, the lift exists by the dimension of the source and the connectivity of the homotopy fiber of the target's Postnikov map. By relative Hurewicz this map is a homology isomorphism below the top degree and a surjection between infinite cyclic groups in the top degree. It is a homotopy equivalence by Whitehead's theorem. Thus at least a fixed positive proportion of the selected manifolds have a common homotopy type at each scale. One such type recurs for infinitely many integer scales.

\section{Equal scalar curvature and equal first Pontryagin class}

We prove Theorem~\ref{same}. Use the congruence modulus \(D\) of Section~\ref{topsec}, increasing it by a factor of two if necessary to make it even. Since \(|\Omega_j|^2=m\), formula \eqref{scalar} for \eqref{cpmetric} gives
\begin{equation}\label{fixedscalar}
 \scal_{g_{r,s;R}}
 =8m(m+1)-\frac{m}{8R^2}\big(r^2+(2r+s)^2\big).
\end{equation}
Thus at fixed \(R\), equality of scalar curvatures is equivalent to equality of the coefficients in \eqref{cptop}. We impose
\begin{equation}\label{annulus}
     r^2+(2r+s)^2=\tfrac{11}{2}R^2,\qquad
     2<\frac{2r+s}{r}<2.05,\qquad r>0.
\end{equation}
Indeed \(r/R=\sqrt{(11/2)/(1+(2+s/r)^2)}\), so \(1<r/R<1.05\) and \(0<s/R<0.053\). In particular the bounds in Section~5.2 apply.

\subsection{Primitive representations in an angular sector}
A Gaussian integer is primitive if no rational prime divides both coordinates.

\begin{lemma}\label{sector}
Fix an open angular sector of positive width, a modulus \(D\ge2\) and a residue \(z\in\Z[\mathrm i]/D\Z[\mathrm i]\) whose coordinates are not both zero modulo any prime dividing \(D\). For an unbounded sequence of positive integers \(N\), the sector contains at least
\[
   \exp\!\left((\log 2+o(1))\,\frac{\log N}{\log\log N}\right)
\]
primitive Gaussian integers of squared modulus \(N\) congruent to \(z\) modulo \(D\). This leading constant is optimal.
\end{lemma}

\begin{proof}
Partition the circle of arguments into finitely many arcs of length less than half the angle of the given sector. For each arc and each unit residue \(\zeta\) in \(\Z[\mathrm i]/D\Z[\mathrm i]\) choose a primitive Gaussian integer \(\gamma\) satisfying
\[
         \gamma\equiv z\zeta^{-1}\pmod D
\]
such that multiplication by \(\gamma\) rotates the whole arc into that sector. The permissible arguments contain an open interval. Multiplication by a unit preserves the condition that the coordinates do not both vanish modulo any prime dividing \(D\). In a square of side \(L\) contained in this angular interval at distance \(O(L)\) from the origin there are \(L^2/D^2+O(L)\) representatives. For each prime \(p\nmid D\) the number divisible by \(p\) is at most \((L/(Dp)+1)^2\). Only \(p\le C L\) need be counted. Summation removes at most
\[
          \frac{L^2}{D^2}\sum_{j\ge2}j^{-2}+O(L\log L)
\]
representatives, proving the claim for large \(L\).

Take the first \(k\) primes \(q_j\equiv1\pmod4\) after excluding the prime divisors of \(D\) and of the norms of all these finitely many multipliers. Each splits into two nonassociate conjugate primes in \(\Z[\mathrm i]\). Choosing one factor of each \(q_j\) gives \(2^k\) distinct products of norm \(q_1\cdots q_k\). A fixed positive fraction of them lie in a single arc and a single unit residue modulo \(D\). Multiply these products by the corresponding \(\gamma\). They are still primitive, since the products have squarefree norm coprime to \(|\gamma|^2\) and \(\gamma\) is primitive. They have the required arguments and residue, with common squared modulus \(N=|\gamma|^2q_1\cdots q_k\). By the prime number theorem in arithmetic progressions \cite{Dav}, \(q_j\sim 2j\log j\). Hence
\[
  \log N=\sum_{j=1}^k\log q_j+O(1)=(1+o(1))k\log k,\qquad
  k=(1+o(1))\frac{\log N}{\log\log N}.
\]
This gives the asserted lower bound.

Conversely, if \(N\) has \(k\) distinct split prime factors, there are at most \(4\cdot2^k\) primitive Gaussian integers of this norm. Indeed, all copies of each split prime must be assigned to just one of its two conjugate factors. Inert primes cannot occur and the ramified prime gives no choice. Since \(k!\le N\), Stirling's formula gives \(k\le(1+o(1))\log N/\log\log N\).
\end{proof}

\subsection{Distinguishing the manifolds and the spectra}
Apply Lemma~\ref{sector} to \(r+\mathrm i(2r+s)\) in the sector \eqref{annulus} with residue \(1+2\mathrm i\) modulo \(D\). Primitivity gives \(\gcd(r,s)=1\). The scales satisfy \(N=11R^2/2\), so \(\log N=2\log R+O(1)\). This gives the size in Theorem~\ref{same}. Conversely, \eqref{fixedscalar} fixes \(N\) at fixed scalar curvature and scale, and \(N=O(R^2)\) in \eqref{pairs}. The upper bound in Lemma~\ref{sector} proves the asserted optimality.

By \eqref{fixedscalar} the scalar curvature is \(8m(m+1)-11m/16\) before the common rescaling by four. Proposition~\ref{window} applies at real scales, and Proposition~\ref{firstdiff} distinguishes all full spectra. In fact, at fixed sum of squares the sum \(3r+s\) already determines the ordered positive pair \(r<2r+s\).

For \(m\ge4\) the class \(u^4\) generates \(H^8(M_{r,s};\Z)\) by the same connectivity argument as for \eqref{pontryagin}. The total Pontryagin class is
\[
   (1+r^2u^2)^{m+1}\big(1+(2r+s)^2u^2\big)^{m+1}.
\]
Consequently
\[
 p_2(TM_{r,s})=
 \left[\binom{m+1}{2}\big(r^2+(2r+s)^2\big)^2
             +(m+1)r^2(2r+s)^2\right]u^4 .
\]
The sum and product determine the two squares up to order. Thus \(p_2\) distinguishes the homeomorphism types by \cite{Nov}. For \(m=2,3\) the integer \(N=r^2+(2r+s)^2\) is odd since \(r\) is odd and \(s\) is even. Thus the common coefficient \((m+1)N\) is odd for \(m=2\) and divisible by four for \(m=3\). By \cite[Theorems~1.8(ii) and~1.9(ii)]{SS}, all quotients in each family are diffeomorphic. Pulling the metrics back to one of them proves the last assertion of Theorem~\ref{same}.

\section{Matching finitely many heat coefficients}

We retain the transverse metric \(g_B\) and length function \(\rho\) in \eqref{metric}. For a smooth one-form \(\beta\) supported in the regular part of \(B\), use its pullback to \(P\) in the metric
\begin{equation}\label{perturb}
 \pi_{r,s}^*g_{r,s;R,\beta}=
 g_B+\rho^2\left(\frac rR\theta-\frac sR\omega+\beta\right)^2.
\end{equation}
The vertical metric and the norms of differentials of invariant functions are unchanged. The volume computation in \eqref{integrate} is also unchanged, since the added form is horizontal. Thus Proposition~\ref{window} holds with the very same eigenfunctions on \(P\) for every \(\beta\).

\subsection{The Heisenberg coefficient}
We first compute the nonzero constant used in the variation. Use the Heisenberg group with orthonormal left invariant fields \(\partial_x,\partial_y+x\partial_z,\partial_z\), and take the compact left quotient by the integer lattice in these coordinates. The volume is one. We recall the spectral calculation of Gordon and Wilson \cite{GW} in this normalization. For the central frequency \(\ell=0\) one obtains the unit flat two-torus. For each \(\ell\in\Z\setminus\{0\}\) the levels are
\[
     4\pi^2\ell^2+2\pi|\ell|(2d+1),\qquad
     d=0,1,\ldots,
\]
each with multiplicity \(|\ell|\) in that frequency. Indeed a function of this frequency has expansion \(e^{2\pi\mathrm i\ell z}\sum_{p\in\Z} f_p(x)e^{2\pi\mathrm i p y}\) with \(f_p(x+1)=f_{p+\ell}(x)\). On the \(p\)-th coefficient the operator is
\[
      -\frac{\dd^2}{\dd x^2}+4\pi^2(p+\ell x)^2+4\pi^2\ell^2 .
\]
For each residue of \(p\) modulo \(|\ell|\) the boundary relation identifies the coefficients on unit intervals with one oscillator on the real line. This gives the stated levels.

Summing over \(d\) and applying Poisson summation to the flat torus part gives the heat trace
\begin{equation}\label{heistrace}
  \frac1{4\pi t}\sum_{\ell\in\Z} e^{-4\pi^2\ell^2t}
       \frac{2\pi\ell t}{\sinh(2\pi\ell t)}+O(t^\infty),
\end{equation}
with the quotient interpreted as one at zero. For every \(j\ge0\), differentiating the Gaussian Poisson formula gives
\[
 \sum_{\ell\in\Z}(2\pi\ell)^{2j}e^{-4\pi^2\ell^2t}
 =\left(-\frac{\dd}{\dd t}\right)^j(4\pi t)^{-1/2}+O(t^\infty)
 =\frac{(2j)!}{4^j j!\,t^j\sqrt{4\pi t}}+O(t^\infty).
\]
Here \(O(t^\infty)\) denotes a remainder of every positive order. The Taylor remainder of \(x/\sinh x\) after degree \(2j\) is bounded on the real line by \(C_j|x|^{2j+2}\). Thus the moment of order \(2j+2\) bounds the normalized remainder in \eqref{heistrace} by \(O(t^{j+1})\). The local heat coefficients are constant by local homogeneity and coincide with the integrated ones. They are
\begin{equation}\label{heis}
    a_j^{\rm H}=\frac{(2j)!}{4^j j!}\,[x^{2j}]\frac{x}{\sinh x},
    \qquad (-1)^j a_j^{\rm H}>0 .
\end{equation}
Indeed \(x/\sinh x=\prod_{\ell\ge1}(1+x^2/(\pi^2\ell^2))^{-1}\) has strictly alternating even coefficients. In particular \(a_1^{\rm H}=-1/12\), in agreement with \eqref{scalar}.

\subsection{Variation of the local coefficients}
Write \(a_j(x,g)\) for the coefficient of \(t^j\) in the diagonal heat kernel after removal of \((4\pi t)^{-n/2}\). We use the local invariance theorem for the scalar Laplacian \cite[Section~2.4 and Lemma~4.8.6]{Gil}, \cite[Eq.~(4.1)]{Vas}. The coefficient is a universal sum of complete contractions of products of \(\nabla^b\Rm\), with total weight \(2j\) when \(\nabla^b\Rm\) has weight \(b+2\).

\begin{lemma}\label{leading}
For fixed \(r,s,R\) the local coefficient \(a_j(x,g_{r,s;R,\beta})\) is polynomial of degree at most \(2j\) in \(\beta\) and its derivatives. If \(\dd\beta\) has rank at most two, the homogeneous part of degree \(2j\), for \(j\ge1\), is
\begin{equation}\label{topterm}
          a_j^{\rm H}\,\rho^{2j}|\dd\beta|_{g_B}^{2j}.
\end{equation}
\end{lemma}

\begin{proof}
Use horizontal lifts \(E_i\) of a local orthonormal frame on \(B\) for \eqref{perturb}, completed by the vertical unit vector \(Z\). In the brackets of these fields only the following entries depend on \(\beta\). They satisfy
\[
 \langle[E_i,E_l],Z\rangle
 =-\rho\left(\frac rR\dd\theta-\frac sR\dd\omega+\dd\beta\right)(E_i,E_l).
\]
All bracket and connection coefficients are basic and affine in the form and its derivatives. Differentiating a basic component by \(E_i\) differentiates it in the fixed base frame, and differentiation by \(Z\) gives zero. Hence ordinary frame derivatives do not increase degree.

In \(\Rm\), the derivatives of the connection coefficients have degree at most one. The products of two connection coefficients and the bracket times connection terms have degree at most two. In a covariant derivative the degree increases by at most one, and it can increase only through multiplication by a connection coefficient. Thus \(\nabla^b\Rm\) has degree at most \(b+2\). Its part of that degree is obtained using only the linear bracket terms, treating them as constant at the point. Indeed this holds for curvature by the preceding calculation and then inductively for each covariant derivative. The weight formula gives the degree bound for \(a_j(x,g)\).

The constant bracket just obtained is
\[
       [E_i,E_l]=-\rho\,\dd\beta(E_i,E_l)Z,\qquad [E_i,Z]=0 .
\]
If it is nonzero, the rank assumption gives one orthonormal two-plane with bracket of length \(\rho|\dd\beta|\) and a flat orthogonal factor outside the three-dimensional Lie algebra. The flat factor contributes only its constant heat coefficient after normalization. Every contraction of weight \(2j\) for the remaining bracket equals its unit-bracket value times \((\rho|\dd\beta|)^{2j}\), by the same degree calculation. Formula \eqref{heis} proves \eqref{topterm}. If the bracket vanishes, the top part vanishes.
\end{proof}

\subsection{Preserving nonnegative sectional curvature}
The product metric on \(\CP^m\times\CP^m\) has flat planes spanned by one vector in each factor. For any connection in \eqref{perturb}, the horizontal lift of such a plane has curvature \(-3F(X,Y)^2/4\) by \eqref{horiz}, where \(F(X,Y)\) is the vertical bracket component in a unit frame. Nonnegative curvature thus forces \(F(X,Y)=0\) on every such plane. In particular, varying the connection alone cannot give strict positivity with this transverse metric.

For comparison, Liu and Xu study positive curvature on products of \(S^2\) with projective planes. Their criterion for \(S^2\times\CP^2\) allows a change of the horizontal metric \cite[Proposition~6.1]{LX3}. For \(S^2\times\mathbb{HP}^2\) and \(S^2\times\mathbb{OP}^2\) they keep the projection onto \(S^2\) a Riemannian submersion and include a second-order correction to the fiber metric \cite[Proposition~2.1]{LX4}. Here we keep both the transverse metric and the circle length fixed to preserve the low spectral data. We must control the curvature of all planes near the flat ones.

We take \(\beta\) to be the pullback of a form on the first \(\CP^m\). For \(X,Y\) orthonormal and horizontal, the bracket form measured in unit vertical length, up to sign, is
\[
        \frac{r}{2R}\Omega_1+\frac{2r+s}{2R}\Omega_2
                      +\tfrac14\dd\beta.
\]
At \(\beta=0\) the horizontal curvature is at least \(\sum_{i=1}^2|X_i\wedge Y_i|^2\) by Section~5.2. Since \(|\dd\beta(X,Y)|\le\|\dd\beta\|_\infty|X_1\wedge Y_1|\) and \(|\Omega_i(X,Y)|\le|X_i\wedge Y_i|\), the change of the squared bracket in \eqref{horiz} is bounded by \(C\|\dd\beta\|_\infty\sum_{i=1}^2|X_i\wedge Y_i|^2\) for \(\|\dd\beta\|_\infty\le1\). Thus for small \(C^2\) variations and ratios near \((1,0)\), \eqref{horiz} and \eqref{vert} give
\[
 K(X,Y)\ge\tfrac12\sum_{i=1}^2|X_i\wedge Y_i|^2,\qquad
 K(X,Z)\ge\tfrac1{32}.
\]
The mixed term follows by differentiating \(\nabla_Y Z\) in the connection formulas of Section~3. Both K\"ahler forms are parallel, \(\rho\) is constant and \((\nabla_Y^B\dd\beta)(X,X)=0\). Hence
\[
 |\langle\Rm(X,Y)Z,X\rangle|
 =\tfrac18|(\nabla^B_X\dd\beta)(Y,X)|
 \le\tfrac18\|\nabla^B\dd\beta\|_\infty |X_1\wedge Y_1|.
\]
Every plane admits an orthonormal basis \(X,aY+bZ\) of this form with \(a^2+b^2=1\). For \(\|\nabla^B\dd\beta\|_\infty\le1/2\) we get
\begin{align*}
 K(X,aY+bZ)
 &\ge \tfrac12a^2|X_1\wedge Y_1|^2+\tfrac1{32}b^2
                   -\tfrac18|ab|\,|X_1\wedge Y_1|\\
 &=\tfrac12\left(|a|\,|X_1\wedge Y_1|-\tfrac18|b|\right)^2
                   +\tfrac3{128}b^2\ \ge0 .
\end{align*}
Equality forces \(b=0\). The horizontal lower bound then gives \(X_i\wedge Y_i=0\) for both \(i\). Conversely, if \(b=0\) and both wedges vanish, the projected plane is spanned by a vector in each factor. Its base curvature and the vertical bracket vanish, so \(K(X,Y)=0\). These horizontal lifts are therefore exactly the flat planes.

The strict Ricci lower bound persists uniformly. Indeed the curvature components in the horizontal frame and \(Z\) depend continuously on the two ratios and the two-jet of the perturbation. At \((1,0)\) and \(\beta=0\) the Ricci tensor is bounded below by \(g/16\). Compactness gives a lower bound of \(1/32\) on unit vectors after shrinking the neighborhood.

\subsection{Independent variation and the choice of manifolds}
We now prove Theorem~\ref{secondheat}. In cases (i) and (iii) choose \(k+1\) disjoint coordinate balls with compact closures in the regular part of \(B\). In case (ii) choose the balls in the first \(\CP^m\) and pull all forms back to \(B\). In each ball choose a compactly supported one-form \(\beta_i=f_i\,\dd x^1\) with \(\dd\beta_i\not\equiv0\). Its differential has rank at most two. Vary the connection in \eqref{perturb} by \(\beta=\sum_{i=1}^{k+1}b_i\beta_i\). For \(1\le j\le k+1\) consider the mean coefficients
\[
              \frac{a_j(g_{r,s;R,\beta})}{\vol(M_{r,s},g_{r,s;R,\beta})}
       =\frac{1}{\vol(M,g)}\int_M a_j(x,g_{r,s;R,\beta})\dV_g .
\]
On the right the local invariant is viewed as a basic function on \(M\) by \eqref{integrate}. The bracket calculation shows that these means are polynomials in the connection parameters and in \(r/R,s/R\). In particular they extend to real ratios in a neighborhood of \((1,0)\), independently of the existence of a global quotient there. At \((1,0)\) they are the means on \(M\) for \(g_B+\rho^2(\theta+\beta)^2\).

At any point at most one of the forms \(\beta_i\) has a nonzero jet. Thus the change in each mean is the sum of its changes when the parameters vary one at a time. In particular, column \(i\) of the Jacobian depends only on \(b_i\). By Lemma~\ref{leading} the terms of degree \(2j\) in the \(j\)-th mean are exactly
\begin{equation}\label{jac}
 \frac{a_j^{\rm H}}{\vol(M,g)}
 \sum_{i=1}^{k+1} b_i^{2j}\int_M\rho^{2j}|\dd\beta_i|^{2j}\dV_g .
\end{equation}
Each integral in \eqref{jac} is strictly positive. By \eqref{heis}, the derivative in row \(j\), column \(i\) is a polynomial of degree \(2j-1\) in \(b_i\) with nonzero leading coefficient. The largest possible total degree in the determinant is \(\sum_{j=1}^{k+1}(2j-1)=(k+1)^2\). Each permutation contributes a nonzero monomial of this degree, and the exponents \(1,3,\ldots,2k+1\) determine the permutation. Hence these terms cannot cancel. At ratios \((1,0)\) the determinant is a nonzero polynomial, so it cannot vanish throughout any neighborhood of the origin.

Start with the metric of Section~5.1, Section~5.2 or Theorem~\ref{positive}, as appropriate. For small connection perturbations and ratios close to \((1,0)\), the proof of Lemma~\ref{open} applies to \eqref{perturb}. The horizontal space for the quotient of \(P\) is still \(\ker\omega\) after adding \(\omega^2\). Thus strict positive sectional curvature persists in cases (i) and (iii), and we have a common upper sectional curvature bound in every case. Section~8.3 gives the lower bounds in case (ii). We choose the point of nonzero determinant within this neighborhood.

Apply the inverse function theorem to the map that keeps the two ratios and sends the connection parameters to the \(k+1\) mean coefficients. Its derivative is block triangular with the identity and the preceding Jacobian on the diagonal. Its image contains the product of a neighborhood of \((1,0)\) and an open box of mean coefficients. We take the box and the neighborhood small enough that the local inverse takes values in the curvature neighborhood.

Fix the first \(k\) entries in the box. Choose \(\epsilon\) small enough in \eqref{pairs} and apply Lemma~\ref{count} to the topological form alone, using the congruences of the corresponding construction in Sections~5 and~6. For each selected pair prescribe a different last entry in the box. The resulting volumes agree by \eqref{integrate}. Hence the integrated heat coefficients agree through \(a_k\), and \(a_{k+1}\) separates the spectra. The low spectral data remain identical by Proposition~\ref{window}. A common constant rescaling by \(C\) multiplies \(a_j\) by \(C^{n/2-j}\), which preserves all the asserted equalities and distinctions. This proves Theorem~\ref{secondheat}.

\begin{corollary}\label{together}
For every fixed \(k\ge1\), the families in Theorem~\ref{same} can also be constructed with equal \(a_0,\ldots,a_k\) and pairwise different \(a_{k+1}\) if homogeneity and pointwise constancy of scalar curvature are omitted. The size, curvature bounds and all topological conclusions of that theorem are preserved.
\end{corollary}

\begin{proof}
Use the neighborhood of ratios in the preceding argument. For small \(\epsilon>0\) impose
\[
     r^2+(2r+s)^2=(5+\epsilon)R^2,\qquad
     r>0,\qquad 0<s/r<\epsilon/10 .
\]
Then \(1<r/R\le\sqrt{1+\epsilon/5}\) and \(s/R<\epsilon\) for \(0<\epsilon<1\). Both ratios lie in the required neighborhood for small \(\epsilon\). Apply Lemma~\ref{sector} as in Section~7.2 and prescribe the mean coefficients as above. The connection variation changes neither the bundle nor its characteristic classes.
\end{proof}

\newpage
\section*{Lean verification}
The \href{https://github.com/kridomss/lean-playground/tree/main/common-low-eigenvalue}{\texttt{CommonLowEigenvalue} library on GitHub} verifies selected steps in Lean~4. These include the character bound, the selection estimate given the collision count, the first spectral disagreement given the mode data, the arithmetic of the weights and the flat-plane criterion given the curvature bounds. For the heat variation, Lean uses the degree of each entry and the dependence of each column on a single variable to prove that every open box contains a point with invertible Jacobian. It also verifies the choice of distinct last coefficients given a common box in the image. The geometric constructions, spectral decompositions, topological classification, lattice asymptotics and local heat calculation remain outside Lean.

\end{document}